\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[A local volume maximum at the helix]{A quantitative local maximum at the helix\\ for the volume of a convex hull}
\begin{abstract}
The one-turn helix is a strict local maximizer, modulo
isometries, for hull volume among unit-speed space curves
in the $C^{1,1}$ topology. We bound the volume deficit below
by a constant times the squared $L^2$ distance of the tangent
from the helical tangent after alignment. We make no convexity
assumption on the competing curve. In fact the same estimate
holds for the absolute determinant integral. The main step
is to show that triples of tangents with the wrong sign
cost less than the spectral gap in the signed integral.
\end{abstract}
\maketitle

\section{Result}
Set $a=\sqrt{2/3}$, $b=1/\sqrt3$ and
\[
  h(t)=(a\cos 2\pi t,a\sin 2\pi t,b),\qquad
  H(t)=\int_0^t h(s)\,ds,\qquad 0\le t\le1.
\]
The question of the largest convex hull volume for a space
curve of length one is discussed by \cite[II.4]{K}.
The helical value for convex curves comes from the classical
isoperimetric problem \cite{N}. We address a neighborhood
of the helix allowing competitors with determinants of
either sign. The first-variation test in \cite{V} allows
shrinking branches but gives zero derivative on smooth
variations. Here the loss is quadratic.

Write $u$ for the unit tangent of an arclength parametrized
curve $\gamma$ of length one. To align it, put its mean
along the positive third axis and rotate in the other two
coordinates to make the first positive Fourier coefficient
of $u_1+\mathrm i u_2$ positive real. Choose handedness
so that we are near $h$. Write
\[
     e=u-h,\qquad E=\int_0^1 |e|^2,\qquad
     \eta=\max|e|,\qquad \epsilon=10^{-21}.
\]

\begin{theorem}\label{main}
If $\eta\le\epsilon$ and $\operatorname{Lip}(e)\le\epsilon$
in aligned coordinates on the interval, then
\[
  6\,\vol_3(\conv\gamma)+E/500
       \le \frac{1}{3\sqrt3\pi}.
\]
In particular $H$ is a strict local maximum up to isometry
among unit-speed $C^{1,1}$ curves, with value
$1/(18\sqrt3\pi)$.
\end{theorem}
The mean and first Fourier coefficient at $h$ are nonzero.
Thus the required rotations can be chosen continuously
near $h$, first aligning the mean by the small rotation
and then choosing the phase. This gives an actual neighborhood
in the norm controlling the suprema of position and tangent
and the Lipschitz seminorm of the tangent. The endpoints
of the perturbed tangent need not coincide.
The value for $H$ follows also by scaling the ruled surface
calculation of \cite{V}. We do not claim a global maximum.

\section{The signed gap}
Write $\Delta=\{0<t_1<t_2<t_3<1\}$ and put
\[
 D_u=\det(u(t_1),u(t_2),u(t_3)),\quad
 J=\int_\Delta D_u,\quad A=\int_\Delta(-D_u)_+ .
\]
We use the absolute determinant inequality \cite{T}
\begin{equation}\label{absolute}
        6\,\vol_3(\conv\gamma)\le\int_\Delta |D_u|=J+2A .
\end{equation}
For completeness, add segments of an inscribed polygonal
path one by one. Adding the last step increases hull volume
by at most one third its length times the area of the
previous projection perpendicular to it. Indeed the cones
to the new endpoint over visible faces have heights at most
the corresponding normal components of the step. Their
projected bases have disjoint interiors since the visible
faces are on the upper graph in the step direction.
In the plane the same argument gives half the projected
length times transverse width, bounded using the sum of
the remaining absolute transverse increments. This proves
the finite determinant bound by summing over triples, with
degenerate hulls covered by approximation. Integrating
each increment and using the triangle inequality gives
\eqref{absolute} on passage to the limit.

Let $m=\int u_3\ge1/2$, $z=u_1+\mathrm i u_2$, and
$z_k=\int_0^1 z(t)e^{-2\pi\mathrm i kt}\,dt$. Then $z_0=0$,
$z_1=\rho>0$. Put
\[
    \sigma^2=\int(u_3-m)^2,\quad R=\sum_{k\ne0,1}|z_k|^2,
    \quad U=\sigma^2+R .
\]
By Parseval $m^2+\rho^2+U=1$. We have
\[
 J=\left(\int u\right)\cdot\int_{s<t} u(s)\times u(t)\,ds\,dt
   = \frac{m}{2\pi}\sum_{k\ne0}\frac{|z_k|^2}{k}.
\]
Indeed the three placements of the singleton time have signs
$+,-,+$. The planar integral is the imaginary part of
$\int\overline{Z}z$ for $Z(t)=\int_0^t z$. This primitive
is periodic, so its nonconstant coefficients are
$z_k/(2\pi\mathrm i k)$ by integration by parts.
Thus for $J_*=b(1-b^2)/(2\pi)$,
\begin{align*}
 2\pi(J_*-J)&\ge (m-b)^2(m+2b)+m(\sigma^2+R/2)\\
             &\ge ((m-b)^2+U)/4 .
\end{align*}
Here $1/k\le1/2$ off modes zero and one, and
$3b^2=1$. Moreover
\[
 (a-\rho)^2
 =\frac{((m-b)(m+b)+U)^2}{(a+\rho)^2}
 \le13((m-b)^2+U)
\]
by $a>0.8$, $m+b\le2$ and $0\le U\le1$. Since
$E=(m-b)^2+U+(a-\rho)^2$, we get
\begin{equation}\label{signed}
                         J_*-J\ge E/400.
\end{equation}

\section{Where the sign can change}
The three cyclic gaps are $t_2-t_1,t_3-t_2,1-t_3+t_1$.
Call the last one the end gap. Sort the three sizes as
$r\le d\le1-r-d$, ignoring ties of measure zero. Put
$M=\max_i|e(t_i)|$. The reference determinant is
\[
 D_h=4a^2b\sin(\pi r)\sin(\pi d)\sin(\pi(r+d))
                      \ge10rd^2 .
\]
This follows from the circle chord formula and
$\sin(\pi x)\ge2\min(x,1-x)$, since $1-r-d\ge d$.

Use the common vertex of gaps $r,d$ as base, and subtract
its tangent from the other two columns. The corresponding
reference differences have lengths at most $6r,6d$ by
periodicity. At least one of these gaps is internal.
For an internal gap $q$, the perturbed difference has length
at most $7q$ and the error in that difference is bounded by
both $\epsilon q$ and $2M$. For the end gap we use only
$2M$ for the error.

Replace the base column first, then the difference along
an internal gap, then the other difference. By multilinearity
and Hadamard's inequality,
\[
             |D_u-D_h|\le36Mrd+12Md+14Md\le100dM .
\]
If $r$ is internal, replace its difference second and use
the Lipschitz bound there. This gives
\[
             |D_u-D_h|\le36\epsilon rd+6\epsilon rd+
                               14r\epsilon\le56r\epsilon .
\]
Consequently on $D_u<0$ we have
\begin{equation}\label{bad}
   -D_u\le100dM,\qquad rd<10M,\qquad
   d^2<6\epsilon\quad\text{if $r$ is internal}.
\end{equation}
The distinction matters since the Lipschitz bound does
not pass across the ends.

\section{Integrating the error}
Put $\delta=10^{-9}$. First consider $d\le\delta$.
Split according to the six assignments of gap sizes and
the index $i$ realizing $M$. On each piece use
$t_i,r,d$ as coordinates. The Jacobian has absolute value
one, since two cyclic gaps determine the two successive
ordinary gaps by a translation and a unimodular linear map.
For fixed $t_i,d$, \eqref{bad} restricts $r$ to an interval
of length at most $10|e(t_i)|/d$. The resulting contribution
is at most
\[
     18\int_0^1\int_0^\delta
         100d|e(t)|\,\frac{10|e(t)|}{d}\,dd\,dt
                   =18000\delta E .
\]

For $d>\delta$ the shortest gap must be the end gap since
$6\epsilon<\delta^2$. Use $t_1,r,d$ and the two orders
for the internal gaps. Here $0<t_1<r$, gaining an extra
factor of $r$. Bounding $M$ by $\eta$ gives at most
\[
 2\int_\delta^1 100d\eta\int_0^{10\eta/d} r\,dr\,dd
          =10000\eta^3\log(1/\delta)\le300000\eta^3 .
\]
At a maximum of $|e|$, one side has available length
at least $1/2$. On that side $|e|\ge\eta/2$ over length
$\eta/(2\epsilon)$, so $\eta^3\le8\epsilon E$. Combining,
\[
      A\le(18000\delta+2400000\epsilon)E .
\]
Equations \eqref{absolute} and \eqref{signed} now give
$6\,\vol_3(\conv\gamma)+E/500\le J_*$, as claimed.
Indeed the same conclusion holds with $\int_\Delta|D_u|$
in place of six times volume.

\section{A consequence for connected sets}
\begin{corollary}
Let $F$ be a compact connected set of length one in space.
Suppose the distribution of unoriented tangent lines under
length measure equals the distribution of $\mathbb R u(t)$
under uniform time for a unit field $u$ satisfying the
aligned bounds in Theorem~\ref{main}. Then
\[
              6\,\vol_3(\conv F)+E/500\le J_*.
\]
Equality in the helical volume bound requires a congruent
copy of the helix.
\end{corollary}
\begin{proof}
Use the absolute determinant inequality for connected sets
as in \cite{O}. Its right hand side for six times volume
is one sixth the expected absolute determinant of three
independent unit representatives. This equals
$\int_\Delta|D_u|$ by symmetry, regardless of signs
and traversal order. The bound follows from Section 4,
which applies to the primitive of $u$. At the helical
value $E=0$, so the tangent law is exactly the helical
one. It gives zero mass to each plane and samples are
orderable almost surely by the circle formula. Thus the
equality assertion of \cite{O} applies.
\end{proof}
This is a condition on a parametrization of the law.
No claim of local optimality in Hausdorff distance among
connected sets is made.

The file \texttt{Item20LocalHelix.lean} checks the scalar
spectral estimates, implications for the two smallest gaps,
the peak estimate from its interval bound and the final
constants. The determinant, Fourier and integration arguments
are written proofs. The small numerical neighborhood was
chosen for simplicity.

\end{document}